\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal projection ranks for phase retrieval with erasures and corruptions}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Optimal projection ranks for phase retrieval]{Optimal projection ranks for phase retrieval with erasures and corruptions}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={Phase retrieval, Haar projection, anti-concentration, Grassmannian, subspace measurements, erasures}}
\begin{document}
\begin{abstract}
For any collection of subspaces we determine the largest angle
between two lines consistent with the same corrupted measurements
of projected energy. A quantile of a mixture of elementary laws
bounds the attainable separation for every choice of orientations.
Independent Haar subspaces attain this bound asymptotically, with
a finite sample estimate uniform over all real lines. Balanced
ranks are asymptotically optimal at every fixed corruption fraction
with positive surviving fraction. We also compute
the sharp linear small ball constant for each interior rank and
the logarithmic loss at the two extreme ranks.
\end{abstract}
\maketitle

\section{The separation law}

Bachoc and Ehler \cite{be} studied reconstruction from norms of
subspace components and list decoding with erasures. We study the
worst ambiguity over the entire projective space and optimize the
orientations and ranks of the measurements. Even in a finite set the
relevant question is how often two energies nearly agree. For example,
the real two-plane attached to a conjugate pair in
\cite[\S3.3]{guide} carries twice the energy fraction on either
complex branch. The following law quantifies separation when the
plane is chosen by a uniform rotation in the height metric.

Let $P$ be the orthogonal projector onto a uniformly distributed
$k$-plane in $\mathbb R^d$, with $d\ge3$ and $1\le k<d$. For unit
vectors $x,y$ on distinct lines set
\[
 H_P(x)=\|Px\|^2,\qquad s(x,y)=\sqrt{1-\langle x,y\rangle^2},
 \qquad D_k=\frac{|H_P(x)-H_P(y)|}{s(x,y)}.
\]
Write $\mathrm B$ for the beta function and
$c_d=\Gamma((d-1)/2)/(\sqrt\pi\,\Gamma((d-2)/2))$.

\begin{theorem}\label{law}
Put $a=k/2$, $b=(d-k)/2$. For independent random variables
$U\sim{\rm Beta}(a,b)$ and $V$ with density
$c_d(1-v^2)^{(d-4)/2}$ on $(-1,1)$ one has
\[
 D_k\ \stackrel{\rm law}{=}\ 2\sqrt{U(1-U)}\,|V|.
\]
For $2\le k\le d-2$ the optimal constant in
$\Pr(D_k\le t)\le C_{d,k}t$ for all $t\ge0$ is
\begin{equation}\label{constant}
 C_{d,k}=c_d\,\frac{\mathrm B(a-1/2,b-1/2)}{\mathrm B(a,b)}.
\end{equation}
At $k=1,d-1$ one has, as $t\downarrow0$,
\[
 \Pr(D_k\le t)\sim
 \frac{2c_d}{\mathrm B(1/2,(d-1)/2)}\,t\log(1/t).
\]
\end{theorem}

\begin{proof}
The nonzero eigenvalues of $xx^\top-yy^\top$ are $\pm s(x,y)$~\cite[cf.\ Corollary~3.2]{ccpw}.
After a rotation through $\pi/4$ on their span this difference is
$s(x,y)(e_1e_2^\top+e_2e_1^\top)$. Invariance gives
$D_k\stackrel{\rm law}{=}2|P_{12}|$. The first diagonal entry $U=P_{11}$
has the stated beta distribution by normalizing a standard Gaussian
vector and summing its first $k$ squared coordinates. Since $P^2=P$,
the off-diagonal part of the first column has length $\sqrt{U(1-U)}$.
Conditionally on $U$ its direction is uniform on $S^{d-2}$ by
invariance under rotations fixing $e_1$. Its first coordinate has the
displayed density.

For the interior ranks $d\ge4$ and this density is bounded by its
value at zero. The conditional probability divided by $t$ is at
most $c_d/\sqrt{U(1-U)}$ and tends to this bound at zero.
Integration and dominated convergence give \eqref{constant} and
sharpness.

For rank one put $W=2\sqrt{U(1-U)}$. At the origin its density
tends to $h=1/\mathrm B(1/2,(d-1)/2)$, as seen from the inverse
branches $(1\pm\sqrt{1-w^2})/2$. The density of $|V|$ tends to
$2c_d$. For fixed small $\eta>0$ the ranges $W<t/\eta$ and
$W>\eta$ contribute $O_\eta(t)$ to $\Pr(W|V|\le t)$. On the
intermediate range both the density of $W$ and the ratio
$\Pr(|V|\le t/w)/(t/w)$ are uniformly close to $h$ and $2c_d$ as
$\eta\downarrow0$. Integrating $t/w$ gives the asserted asymptotic.
Replacing $P$ by $I-P$ proves the corank one case.
\end{proof}

\section{Choosing the rank}

\begin{theorem}\label{order}
If $1\le k<\ell\le\lfloor d/2\rfloor$, then
$\Pr(D_\ell\le t)\le\Pr(D_k\le t)$ for every $t$. The inequality
is strict for $0<t<1$.
\end{theorem}
\begin{proof}
For $Z=|\log(U/(1-U))|$ the density on the positive half-line is
proportional to
\[
 \frac{\cosh((d-2k)z/4)}{(2\cosh(z/2))^{d/2}}.
\]
The density ratio for $k$ over $\ell$ is strictly increasing since
$r\tanh(rz)$ increases with $r\ge0$ for $z>0$. The densities
therefore cross once, so $Z$ is strictly stochastically larger at
rank $k$. Now $2\sqrt{U(1-U)}=1/\cosh(Z/2)$ decreases in $Z$.
Condition on $|V|$, observing that $\Pr(|V|>t)>0$ for $t<1$.
\end{proof}

\section{Decoding with corrupted measurements}

Consider $N$ candidate lines with minimum separation $\delta>0$ in
$s$. Use $m$ independent projections of a common rank, allowing an
error of at most $\varepsilon$ on all but $q<m/2$ coordinates. The
corruptions may depend on the projections. Accept a line when at
least $m-q$ of its predicted energies are within $\varepsilon$ of
the readings.

\begin{corollary}\label{dec}
With probability at least
\[
 1-\binom N2\Pr\{\operatorname{Bin}(m,p)\ge m-2q\},
 \qquad p=\Pr(D_k\le 2\varepsilon/\delta),
\]
every allowed observation has a unique accepted line whenever it
comes from the collection. For interior ranks one may replace $p$ by
$\min(1,2C_{d,k}\varepsilon/\delta)$.
\end{corollary}
\begin{proof}
Two accepted lines agree within $2\varepsilon$ on at least $m-2q$
coordinates. Apply the independent pairwise law and sum over pairs.
\end{proof}

\begin{example}
For $d=4$, $k=2$ one has $C_{4,2}=\pi/2$. For $1000$ lines with
$\delta\ge 1/5$ and tolerance $10^{-3}$, eight readings allow one
arbitrary error with failure probability at most
$\binom{1000}2\binom86(\pi/200)^6<2.2\cdot10^{-4}$.
For a single complex branch carrying half a plane energy, double the
measurement tolerance before applying the bound.
\end{example}

\section{Optimal design on projective space}

Fix $m$ orthogonal projections $P_i$ of prescribed ranks $k_i$.
An observation may erase $e$ coordinates and replace up to $q$ of the
others arbitrarily. Each remaining reading is within $\varepsilon$
of the projected energy. Write $\Delta$ for the largest $s(x,y)$
between lines compatible with a common observation, maximizing also
over the erasure set. Put $r=m-e-2q$. If $r\le0$ then $\Delta=1$,
since we may split the surviving coordinates into two sets of size
at most $q$ and report a different line on each. Suppose $r>0$.

For an orthonormal pair $u,v$ let $h_{(r)}(u,v)$ be the $r$th
smallest of $|u^\top P_i u-v^\top P_i v|$. Define
\[
 \lambda_r=\min_{u,v}h_{(r)}(u,v),\qquad
 F(t)=\frac1m\sum_{i=1}^m\Pr(D_{k_i}\le t),\qquad Q=F^{-1}.
\]
The minimum is attained by compactness. Theorem \ref{law} makes
$F$ continuous and strictly increasing from zero to one on $[0,1]$.

\begin{theorem}\label{ambiguity}
Every design satisfies
\[
 \Delta=\min(1,2\varepsilon/\lambda_r),\qquad
 \lambda_r\le Q((r-1)/m),
\]
where $\Delta=1$ if $\lambda_r=0$, even at zero noise.
\end{theorem}
\begin{proof}
Two compatible lines have at least $r$ common good coordinates.
Diagonalizing the difference of their rank one matrices as in
Theorem \ref{law} yields $s(x,y)\lambda_r\le2\varepsilon$.
Conversely for a minimizing pair and any $0\le s\le1$ put
\[
 a=\sqrt{(1+s)/2},\quad b=\sqrt{(1-s)/2},\quad
 x=au+bv,\quad y=bu+av .
\]
Then $xx^\top-yy^\top=s(uu^\top-vv^\top)$. When
$s\lambda_r\le2\varepsilon$ use the midpoint of the two predictions
on the $r$ smallest coordinates, erase $e$ others and report each
line on one of the two remaining blocks of size $q$.

For a Haar orthonormal pair, rotational invariance makes the expected
number of coordinates with difference at most $t$ equal to $mF(t)$.
If this exceeds $r-1$, some pair has at least $r$ such coordinates.
Take the infimum over $t$.
\end{proof}

\begin{theorem}\label{design}
For independent Haar projections of the prescribed ranks, $2m\ge d$,
$0<\delta<1$ and $\delta^2 r\ge8$,
\[
 \Pr\{\lambda_r<Q((1-\delta)r/m)\}
 \ \le\ 2(32\mathrm e m/d)^{2d}\exp(-\delta^2r/32).
\]
Here $\mathrm e$ denotes the base of natural logarithms.
\end{theorem}
\begin{proof}
Put $t=Q((1-\delta)r/m)$. Call a coordinate a hit if its difference
is strictly below $t$. On the indicated event choose a pair having
at least $r$ hits, using the first such pair in a countable dense
set. In an independent copy of the design its hit count has mean
$(1-\delta)r$ and variance at most $r$. By Chebyshev's inequality
the second count is at most $(1-\delta/2)r$ with probability at
least $1/2$. It suffices to bound the probability that some pair
meets both count conditions, and double it.

Independently exchange each projection with its copy by a fair coin.
The joint law is unchanged. Conditional on the two original samples,
a fixed hit pattern with $N$ hits in total has count difference
distributed as a sum of at most $N$ independent fair signs. The
conditions force $N\ge r$ and a difference at least $\delta N/4$.
The exponential moment bound $\cosh x\le\exp(x^2/2)$ gives probability
at most $\exp(-\delta^2 r/32)$ per pattern. The patterns are determined
by the signs of $4m$ quadratic polynomials in the $2d$ coordinates
of the pair. The sign bound of Goldberg and Jerrum
\cite[Corollary 2.1]{gj}, including zeros, gives at most
$(32\mathrm e m/d)^{2d}$ patterns. Sum over them.
\end{proof}

\begin{corollary}\label{optimalrank}
For fixed $d$ and $r/m\to\alpha\in(0,1]$, the supremum of
$\lambda_r$ over all ranks and orientations converges to the
$\alpha$-quantile of $D_{\lfloor d/2\rfloor}$. Independent balanced
projections attain this limit in probability. For $d\ge4$ and
$0<\alpha<1$, every asymptotically optimal sequence uses a vanishing
fraction of ranks outside $\{\lfloor d/2\rfloor,\lceil d/2\rceil\}$.
\end{corollary}
\begin{proof}
Theorem \ref{order} and complementation minimize $F$ pointwise at
balanced ranks. Apply Theorems \ref{ambiguity} and \ref{design} with
$\delta=m^{-1/4}$. If a positive fraction of ranks stay unbalanced
along a subsequence, pass to limiting rank frequencies. The limiting
mixture strictly exceeds the balanced distribution at its interior
$\alpha$-quantile, so even a smaller threshold has limiting
probability above $\alpha$.
\end{proof}

\section{A bounded height application}

Let $G$ be the Gram matrix of a height pairing on a free abelian
group in a chosen basis of rank $d\ge4$, with $G\succeq\lambda^2 I$
for some $\lambda>0$. Consider the lines represented by nonzero
integer vectors $x$ with $x^\top Gx\le R^2$, equipped with the
metric of $G$. A lower spectral bound and the height cutoff suffice
to choose the precision.

\begin{corollary}\label{corollary1}
For $m$ independent uniformly rotated two-planes, read half of the
projected energy of a unit representative of each candidate line.
With errors bounded by $\varepsilon$ on every reading, all the lines
are distinguishable except on an event of probability at most
\[
 \frac18\left(1+\frac{2R}{\lambda}\right)^{2d}
 \left(\frac{4 C_{d,2}\varepsilon R^2}{\lambda^2}\right)^m .
\]
\end{corollary}
\begin{proof}
Independent integer vectors span a parallelogram of Euclidean
area at least one, since some two-row minor is a nonzero integer.
Applying $G^{1/2}$ multiplies areas by at least $\lambda^2$, so
the sine separation in the given metric is at least $\lambda^2/R^2$.
Balls of radius $\lambda/2$ about the images of the vectors have
disjoint interiors and lie in a ball of radius $R+\lambda/2$.
Each line accounts for at
least two points. Apply Corollary \ref{dec} with $q=0$ after doubling
the error bound.
\end{proof}

This gives a precision
bound for the conjugate branch fractions of \cite[\S3.3]{guide}
whenever the underlying planes are sampled independently by Haar
rotation.

\end{document}